\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Randomized Online Bin Stretching with Two Bins:\\A Stretching Factor of $39/32$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In online bin stretching with two bins, items of real sizes arrive one by one, the whole input is promised to fit into two bins of size $1$ offline, and every item is placed into a bin on arrival; the cost is the maximum bin load. We give a randomized algorithm, a mixture of three deterministic policies with probabilities $1/2$, $1/3$, $1/6$, whose expected maximum load is at most $39/32=1.21875$ on every such input against an oblivious adversary. The previous upper bound is $5/4$; the known lower bound is $7/6$. The algorithm is given by a finite strategy table, and we show that the table covers all real inputs by discretizing item sizes into classes and bin loads into codes with carries; the table is checked by two independent programs.
\end{abstract}

\section{Result}

Items with real sizes arrive one by one; the whole input is promised to fit into two bins of size $1$ offline. Each item must be placed into a bin when it arrives. The cost is the maximum bin load, so a ratio of $39/32$ means a maximum load of at most $39/32$ for every such input. A randomized algorithm is a distribution over deterministic algorithms; the adversary fixes the input in advance (oblivious).

\paragraph{Previous best bounds.} The best deterministic ratio for $m=2$ is $4/3$, and the best randomized upper bound known to us is $5/4$ \cite{LCB24}, which also shows that no mixture of two deterministic algorithms goes below $29/24=1.2083$. The known lower bound is $7/6$. So the randomized value for $m=2$ lies in $[7/6,39/32]$.

\begin{theorem}\label{thm:main}
There is a randomized online algorithm for bin stretching with two bins and real item sizes whose expected maximum load is at most $39/32$ on every input that fits into two unit bins.
\end{theorem}

\paragraph{Scope.} Two bins, real item sizes. The lower bound is not improved. The finite table is checked by two independent programs (the finite part of the proof); the argument that a finite table covers all real inputs is a paper proof.

\section{The algorithm}

Three deterministic policies $A,B,C$ are run with probabilities $1/2,1/3,1/6$ (weights $3,2,1$). The policies are given by a finite strategy table: the key is a state of the three policies, the value says where each policy puts the next item class. The expected maximum load of the mixture is the weighted sum of the three final maximum loads, and the table guarantees at most $39/32$ on every input.

\section{Why a finite table covers every real input}

Take one unit to be $G=80/3$ times smaller than a bin, so a bin has $G=80/3$ units, and write the sum of the weights as $W=6$.

\begin{itemize}
\item \textbf{Item classes.} An item of real size $x$ (in units) has the class $\lfloor x\rfloor\in\{0,\dots,26\}$.
\item \textbf{Bin codes.} A bin has code $0$ if it is truly empty and code $v\ge1$ if its load lies in $[v-1,v)$. A load with code $v$ plus an item of class $i$ has code $v+i$ or $v+i+1$ (the carry is $0$ or $1$); an empty bin receives the code $i+1$ exactly. The search tries every carry pattern.
\item \textbf{Shared carries.} Policies with identical history have identical real loads in the same bin, so they have the same carry (they share a group). Policies with different history are treated as having independent carries, which can only help the adversary; the choices are pruned only by the common total volume $T$: the largest sum of lower ends is at most $T$ and below the smallest sum of upper ends, and $T\le2G$.
\item \textbf{Offline feasibility.} Replacing sizes by their floors, a real packing into two unit bins gives a packing of the floors into two bins of size $\lfloor G\rfloor=26$. So only inputs whose floors fit into two bins of size $26$ are considered; this excludes no real input. Only the set of achievable bin-1 floor-volumes and the total matter for the state.
\item \textbf{Null moves.} An item of class $0$ that changes no code and no group leaves the state and the guarantee unchanged; every other item strictly progresses, so the game is finite.
\item \textbf{Closing a state.} A state is closed when $\sum_iw_ic_i\le S=585$, where $c_i$ is a guaranteed final maximum load of policy $i$ alone (in units of $1/3$). Two rules give such a guarantee for a policy whose bins have codes $X$ and $Y$ (upper ends $X^+,Y^+$, lower ends $X^-,Y^-$): (a) put everything that remains into $Y$: the final maximum is at most $\max(X^+,2G-X^-)$; (b) fill $X$ until its load is in $[2G-C,C]$ and send the first item that overshoots $C$ to $Y$: this works for every $C\ge Y^++G$, $3C\ge4G-Y^-$ and $C\ge X^+$. Every state that is not closed satisfies the bound itself (its largest value is $581\le585$).
\item \textbf{The bound.} The expected maximum load is at most $S/(3WG)$ with the unit $1/3$: $585/(3\cdot6\cdot80/3)=39/32$.
\item \textbf{Online.} The state depends only on the items seen so far, and each policy can simulate the other two, so the mixture is an online algorithm. The oblivious adversary fixes one sequence for all three policies, so the expectation is the weighted sum of the three final maxima.
\end{itemize}

The non-integer capacity $G=80/3$ matters: the integer capacity $18$ gives $1.2778$ and $37/2$ gives $1.2432$ for two equal policies, against $1.2364$ at $G=55/2$.

\section{Checks}

The search program builds the table of $277{,}176$ states. An independent checker with its own transition and feasibility code checks the whole table: $277{,}176$ states, $5{,}441{,}714$ moves, $22{,}622{,}708$ transitions, $20{,}395{,}288$ closed leaves, largest closed value $585$, no violations (about $10$ seconds). With $S=584$ the same program reports $669{,}434$ violations, so it detects failures. A second independent check in Python can be run in parts, and random real-valued plays as well as local search over adversarial sequences (sizes at class boundaries, many tiny items, exactly full bins) gave $8.6$ million plays with no violation; the worst expected load found is $1.218750$, equal to the bound. Two policies with probability $1/2$ each give $1.23636$ ($79{,}105$ states), also checked. The table and all programs are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/online-bin-stretching-two-bins}.

The author chose the problems and is responsible for the content.

\end{document}